\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={\ensuremath{\alpha}-LDCP{,} the binary locally dense code recognition problem{,} is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-complete for every rational \ensuremath{\alpha} \ensuremath{\in} (1/2{,} 1)},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{\ensuremath{\alpha}-LDCP, the binary locally dense code recognition problem, is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-complete for every rational \ensuremath{\alpha} \ensuremath{\in} (1/2, 1)}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2026-12-17 \ensuremath{\cdot} v1.0.0}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/binary-locally-dense-code-pi2-complete}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/binary-locally-dense-code-pi2-complete/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/binary-locally-dense-code-pi2-complete/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: internally reviewed.

\section{Abstract}\label{abstract}

We prove that, for every fixed rational \ensuremath{\alpha} \ensuremath{\in} (1/2, 1), the problem \ensuremath{\alpha}-LDCP is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-complete. An instance is a binary linear code C with a centre vector s, a distance threshold \ensuremath{\ell}, and a linear read-out T. It is accepted iff (1) every nonzero
codeword has weight at least \ensuremath{\ell}, and (2) for every value u of the read-out, some vector of the coset s + C of weight at most \ensuremath{\alpha}\ensuremath{\ell} has read-out u. Membership in \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}} is a direct \ensuremath{\forall}\ensuremath{\forall}\ensuremath{\exists} formula. Hardness is a deterministic polynomial-time many-one
reduction from McLoughlin's \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-complete binary covering-radius problem. The reduction uses a \emph{degree-t one-hot tensor gadget}. Its coset floor is exact, with every vector of the coset v\ensuremath{_{0}} + C\_gad of weight at least R\ensuremath{^{t}}. Its minimum
distance is at least 2(1 \ensuremath{-} \ensuremath{\theta}\ensuremath{^{t}})R\ensuremath{^{t}} with \ensuremath{\theta} = 65/128, which is proved from Reed--Muller duality, alternating forms and a small-bias row multiset. Taking t = 2 recovers the known ratio of about 2/3, and t \ensuremath{\ge} 4 reaches every ratio above 1/2. The
proof is written by hand and is not machine-checked. A finite census, which uses idealized replicated rows in its end-to-end part, supports it as sanity evidence only.

\section{1. Problem, Prior Work, and Contribution}\label{problem-prior-work-and-contribution}

\subsection{1.1 Problem statement}\label{problem-statement}

A binary code is \emph{locally dense} if it has large minimum distance, yet around a centre s outside the code the coset s + C contains vectors of weight only slightly more than the minimum distance, in every ``direction'' a linear read-out
T can ask about. Deciding whether a given code has such a centre is a natural certification problem for coding-theoretic constructions. Its complexity sits at the second level of the polynomial hierarchy, because it combines a ``for all
codewords'' distance condition with a ``for all read-out values, there exists a short coset vector'' covering condition.

\subsection{1.2 Closest prior work}\label{closest-prior-work}

\begin{itemize}
\tightlist
\item
  \textbf{Covering radius.} McLoughlin (IEEE Trans. Inf. Theory 30(6), 1984) proved that deciding whether the covering radius of a binary linear code is at most r is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-complete. Guruswami--Micciancio--Regev (Comput. Complexity 14, 2005)
  restate it as \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-hardness of the exact covering-radius problem. It is the only external result our proof uses, and it is used as a black box.
\item
  \textbf{Lattice analogue.} Hirahara and Ogitsuka (arXiv:2608.14975, \S{}1.4) proved the lattice analogue of the locally-dense recognition problem and, as we understand their text, left the code version open.
\item
  \textbf{Degree 2.} For t = 2 our gadget is equivalent to Micciancio's construction (CCC 2014, Theorem 2), with codewords of the shape {[}Y, Y + uy\textsuperscript{T}, Y + yu\textsuperscript{T}, Y + uy\textsuperscript{T} + yu\textsuperscript{T}{]} and centre {[}0, 0, 0, uu\textsuperscript{T}{]}. It yields a radius-to-distance
  ratio of about 2/3. Our proof does not use that paper.
\item
  \textbf{What is new.} The ingredients (McLoughlin's theorem, small-bias sets, Reed--Muller duality) are known. The new content is the degree-t generalization with an \emph{exact} coset floor, together with a distance bound that gives the
  ratio 1/(2(1 \ensuremath{-} \ensuremath{\theta}\ensuremath{^{t}})), which tends to 1/2 as t grows.
\end{itemize}

\subsection{1.3 Summary of contributions}\label{summary-of-contributions}

\begin{itemize}
\tightlist
\item
  \texttt{T1}: \ensuremath{\alpha}-LDCP is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-complete for every rational \ensuremath{\alpha} \ensuremath{\in} (1/2, 1) (this paper, \S{}4).
\item
  \texttt{C1}: a finite exhaustive census of the gadget, the distance constants and the reduction on small instances (idealized rows in the end-to-end part). It is sanity evidence only. See \S{}4.8.
\end{itemize}

\section{2. Setup, Definitions, and Assumptions}\label{setup-definitions-and-assumptions}

\textbf{Notation.} F = F\ensuremath{_{2}}. For z \ensuremath{\in} F\ensuremath{^{d}}, \textbar z\textbar{} = wt(z) is the Hamming weight. For functions \ensuremath{\varphi}, \ensuremath{\psi} : F\ensuremath{^{d}} \ensuremath{\to} F, \textbar \ensuremath{\varphi}\textbar{} = \#\{z : \ensuremath{\varphi}(z) = 1\} and \ensuremath{\langle}\ensuremath{\varphi}, \ensuremath{\psi}\ensuremath{\rangle} = \ensuremath{\Sigma}\_z \ensuremath{\varphi}(z)\ensuremath{\psi}(z) mod 2. For vectors, \ensuremath{\langle}y, z\ensuremath{\rangle} = \ensuremath{\Sigma} y\_k z\_k mod 2. The
vectors \ensuremath{\delta}\ensuremath{_{1}}, \ldots, \ensuremath{\delta}\_K are the unit vectors of F\^{}K. For S \ensuremath{\subseteq} {[}d{]}, z\^{}S = \ensuremath{\Pi}\_\{k\ensuremath{\in}S\} z\_k, with z\^{}\ensuremath{\emptyset} = 1. A function f : F\^{}K \ensuremath{\to} F is \emph{even} (resp. \emph{odd}) if \textbar f\textbar{} is even (resp. odd).

\textbf{\ensuremath{\alpha}-LDCP} (\ensuremath{\alpha} = a/b rational, 1/2 \textless{} \ensuremath{\alpha} \textless{} 1, a constant). \emph{Input:} G \ensuremath{\in} F\^{}\{m\ensuremath{\times}n\}, s \ensuremath{\in} F\^{}m, a positive integer \ensuremath{\ell}, and T \ensuremath{\in} F\^{}\{k\ensuremath{\times}m\}. Let C = \{Gx : x \ensuremath{\in} F\ensuremath{^{n}}\}. \emph{Accept} iff

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  every nonzero c \ensuremath{\in} C has wt(c) \ensuremath{\ge} \ensuremath{\ell}, and
\item
  for every u \ensuremath{\in} F\ensuremath{^{k}} there is v \ensuremath{\in} s + C with b\ensuremath{\cdot}wt(v) \ensuremath{\le} a\ensuremath{\cdot}\ensuremath{\ell} (that is, wt(v) \ensuremath{\le} \ensuremath{\alpha}\ensuremath{\ell}) and Tv = u.
\end{enumerate}

\textbf{Covering radius.} For a binary linear code D \ensuremath{\subseteq} F\^{}m, cr(D) = max\_\{y\ensuremath{\in}F\^{}m\} min\_\{d\ensuremath{\in}D\} \textbar y + d\textbar.

\textbf{Source problem (McLoughlin 1984).} COVRAD = \{(D, r) : D \ensuremath{\subseteq} F\^{}m a binary linear code, r \ensuremath{\in} Z, cr(D) \ensuremath{\le} r\} is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-complete under polynomial-time many-one reductions. The complementary question ``cr(D) \ensuremath{\ge} r + 1'' is \ensuremath{\Sigma}\ensuremath{_{2}}\ensuremath{^{p}}-complete,
which is the same theorem. The normalization below accepts D given by a generator matrix or a parity-check matrix, with r in unary or binary, so the exact input convention of the 1984 paper does not matter.

\textbf{Assumptions.} The only unproved assumption of the whole paper is this cited theorem.

\section{3. Main Results}\label{main-results}

\subsection{\texorpdfstring{Theorem 1 (\texttt{T1}): \ensuremath{\alpha}-LDCP is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-complete}{Theorem 1 (T1): \ensuremath{\alpha}-LDCP is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-complete}}\label{theorem-1-t1-ux3b1-ldcp-is-ux3c0ux2082ux1d56-complete}

For every constant rational \ensuremath{\alpha} \ensuremath{\in} (1/2, 1), \ensuremath{\alpha}-LDCP is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-hard under deterministic polynomial-time many-one reductions, and \ensuremath{\alpha}-LDCP \ensuremath{\in} \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}. Hence \ensuremath{\alpha}-LDCP is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-complete. The reduction is not randomized, the problem is not a promise problem, the
codes are binary, and every rational \ensuremath{\alpha} in the open interval is covered. The proof is analytical (\S{}4), is hand-written, and is not machine-checked.

\subsection{\texorpdfstring{Finite census (\texttt{C1}): the gadget and the reduction pass exhaustive small-case
checks}{Finite census (C1): the gadget and the reduction pass exhaustive small-case checks}}\label{finite-census-c1-the-gadget-and-the-reduction-pass-exhaustive-small-case-checks}

A deterministic stdlib-only script (\texttt{verification/census.py}) checks, in exact arithmetic or by exhaustion: the Lemma B constants for 4 \ensuremath{\le} t \ensuremath{\le} 40 and the choice t(\ensuremath{\alpha}) on a grid of 24 values of \ensuremath{\alpha}; the idealized gadget for (K, t) \ensuremath{\in}
\{(2,2), (3,2), (3,3), (2,4), (3,4)\}; AGHP-based gadgets at small field sizes (Q \ensuremath{\in} \{8, 16\}); and the end-to-end reduction on 470 small covering-radius instances at each of \ensuremath{\alpha} = 3/4 (with t = 2) and \ensuremath{\alpha} = 3/5 (with t = 4), with the output
decided by brute force. All checks pass. This is sanity evidence for the proof of \texttt{T1}, not a proof of it. See \S{}4.8 for exactly what it does and does not cover.

\section{4. Method, Construction, and Evidence}\label{method-construction-and-evidence}

\textbf{Proof outline.} (\S{}4.1) Normalize the source problem to a parity-check form CRP*. (\S{}4.2--\S{}4.5) Build a binary \emph{locally dense gadget}: a linear code C\_gad with minimum distance at least 2(1 \ensuremath{-} \ensuremath{\theta}\ensuremath{^{t}})R\ensuremath{^{t}}, a coset v\ensuremath{_{0}} + C\_gad whose
weights are all at least R\ensuremath{^{t}}, a vector v\_x of weight exactly R\ensuremath{^{t}} in that coset for every x \ensuremath{\in} F\^{}K, and a linear read-out T\_L with T\_L v\_x = x. (\S{}4.6) Append the read-out to each codeword, so that the coset vector for x has weight R\ensuremath{^{t}} +
\textbar x\textbar. The covering-radius question then becomes condition (2), and condition (1) holds automatically. (\S{}4.7) Membership in \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}.

\subsection{4.1 Normalized source problem}\label{normalized-source-problem}

\textbf{Lemma 2.2 (syndrome form).} Let H \ensuremath{\in} F\^{}\{k\ensuremath{\times}m\} have full row rank. Then cr(ker H) \ensuremath{\le} \ensuremath{\rho} iff for every u \ensuremath{\in} F\ensuremath{^{k}} there is e \ensuremath{\in} F\^{}m with He = u and \textbar e\textbar{} \ensuremath{\le} \ensuremath{\rho}.

\emph{Proof.} For y \ensuremath{\in} F\^{}m, the set \{y + d : d \ensuremath{\in} ker H\} equals \{e : He = Hy\}. Hence min\_\{d\ensuremath{\in}ker H\} \textbar y + d\textbar{} = min\{\textbar e\textbar{} : He = Hy\}. Full row rank makes y \ensuremath{\mapsto} Hy onto F\ensuremath{^{k}}, so taking the maximum over y is
the same as taking it over all u \ensuremath{\in} F\ensuremath{^{k}}. \ensuremath{\blacksquare}

Without full row rank the right-hand side fails for any u outside the column space of H, while cr(ker H) can still be small, so row reduction is genuinely needed.

\textbf{Definition (CRP*).} An instance is (H, \ensuremath{\rho}) with k \ensuremath{\ge} 1, H \ensuremath{\in} F\^{}\{k\ensuremath{\times}K\} of full row rank, and an integer 0 \ensuremath{\le} \ensuremath{\rho} \ensuremath{\le} K. It is a YES instance iff every u \ensuremath{\in} F\ensuremath{^{k}} is He for some e with \textbar e\textbar{} \ensuremath{\le} \ensuremath{\rho}.

\textbf{Proposition 2.4.} COVRAD reduces to CRP* by a deterministic polynomial-time map \ensuremath{\nu} that always outputs a well-formed CRP* instance.

\emph{Proof.} Let N\ensuremath{_{0}} := ((1), 0) and Y\ensuremath{_{0}} := ((1), 1), with H = (1) \ensuremath{\in} F\^{}\{1\ensuremath{\times}1\}. N\ensuremath{_{0}} is NO, since u = 1 needs \textbar e\textbar{} = 1 \textgreater{} 0. Y\ensuremath{_{0}} is YES, using e = 0 for u = 0 and e = 1 for u = 1. On input (D, r), \ensuremath{\nu} does the
following.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If the input is malformed or r \textless{} 0, output N\ensuremath{_{0}}. Both are NO instances of COVRAD, since cr \ensuremath{\ge} 0.
\item
  Compute a full-row-rank H with ker H = D. If D is given by a generator matrix \ensuremath{\Gamma}, take a basis of D\^{}\ensuremath{\perp} = \{h : \ensuremath{\Gamma}h = 0\}, noting (D\textsuperscript{\ensuremath{\perp})}\ensuremath{\perp} = D. If D is given by a parity-check matrix H\ensuremath{_{0}}, take a basis of its row space. Both
  are Gaussian elimination.
\item
  If H has k = 0 rows, then D = F\^{}m and cr(D) = 0 \ensuremath{\le} r, so output Y\ensuremath{_{0}}.
\item
  Otherwise output (H, min(r, m)). For r \textless{} m nothing changes. For r \ensuremath{\ge} m, (D, r) is YES because cr(D) \ensuremath{\le} m, and (H, m) is YES because H is onto and every preimage has weight at most m.
\end{enumerate}

Correctness of step 4 then follows from Lemma 2.2. Every step is polynomial-time. \ensuremath{\blacksquare}

\subsection{4.2 Biased row multisets}\label{biased-row-multisets}

A multiset \ensuremath{\mathcal{C}} = (c\ensuremath{_{1}}, \ldots, c\_R) of vectors in F\^{}K has \textbf{bias} bias(\ensuremath{\mathcal{C}}) = max\_\{w\ensuremath{\ne}0\} \textbar(1/R) \ensuremath{\Sigma}\_j (\ensuremath{-}1)\^{}\{\ensuremath{\langle}w, c\_j\ensuremath{\rangle}\}\textbar. Write r \textasciitilde{} \ensuremath{\mathcal{C}} for a uniformly random member.

\textbf{Lemma 3.1 (subspace bound).} If V \ensuremath{\subseteq} F\^{}K is a linear subspace of codimension d and bias(\ensuremath{\mathcal{C}}) \ensuremath{\le} \ensuremath{\varepsilon}, then Pr\_\{r\textasciitilde \ensuremath{\mathcal{C}}\}{[}r \ensuremath{\in} V{]} \ensuremath{\le} 2\^{}\{\ensuremath{-}d\} + \ensuremath{\varepsilon}.

\emph{Proof.} 1\_V(r) = 2\^{}\{\ensuremath{-}d\} \ensuremath{\Sigma}\_\{w\ensuremath{\in}V\^{}\ensuremath{\perp}\} (\ensuremath{-}1)\^{}\{\ensuremath{\langle}w,r\ensuremath{\rangle}\} and \textbar V\^{}\ensuremath{\perp}\textbar{} = 2\^{}d.~Taking expectations, the w = 0 term contributes 2\^{}\{\ensuremath{-}d\} and each of the other 2\^{}d \ensuremath{-} 1 terms is at most 2\^{}\{\ensuremath{-}d\}\ensuremath{\varepsilon} in
absolute value. \ensuremath{\blacksquare}

\textbf{Lemma 3.2 (deterministic field).} For \ensuremath{\mu} \ensuremath{\ge} 1, an irreducible polynomial of degree \ensuremath{\mu} over F, and hence F\_Q with Q = 2\^{}\ensuremath{\mu}, can be found deterministically in time poly(Q).

\emph{Proof.} Try the 2\^{}\ensuremath{\mu} monic polynomials of degree \ensuremath{\mu} in a fixed order. Test each by trial division by every polynomial of degree 1, \ldots, \ensuremath{\lfloor}\ensuremath{\mu}/2\ensuremath{\rfloor}. A polynomial is irreducible iff it has no factor of degree at most \ensuremath{\mu}/2, and an
irreducible one exists for every \ensuremath{\mu}. The total cost is O(2\^{}\{1.5\ensuremath{\mu}\} poly(\ensuremath{\mu})) = poly(Q). \ensuremath{\blacksquare}

\textbf{Lemma 3.3 (AGHP powering multiset).} Identify F\_Q with F\^{}\ensuremath{\mu} through the basis 1, z, \ldots, z\^{}\{\ensuremath{\mu}\ensuremath{-}1\}, and let \ensuremath{\langle}\ensuremath{\cdot},\ensuremath{\cdot}\ensuremath{\rangle} be the coordinate dot product, which is F-bilinear on F\_Q. Let \ensuremath{\mathcal{A}}\_\{Q,K\} be the multiset of the Q\ensuremath{^{2}} vectors
r\_\{x,y\} \ensuremath{\in} F\^{}K (x, y \ensuremath{\in} F\_Q) with i-th bit \ensuremath{\langle}x\ensuremath{^{i}}, y\ensuremath{\rangle} (i = 1..K). Then bias(\ensuremath{\mathcal{A}}\_\{Q,K\}) \ensuremath{\le} K/Q.

\emph{Proof.} Fix w \ensuremath{\ne} 0. By bilinearity \ensuremath{\Sigma}\_i w\_i\ensuremath{\langle}x\ensuremath{^{i}}, y\ensuremath{\rangle} = \ensuremath{\langle}p\_w(x), y\ensuremath{\rangle} with p\_w(X) = \ensuremath{\Sigma}\_\{i=1\}\^{}K w\_i X\ensuremath{^{i}}, a nonzero polynomial of degree at most K. For fixed x, E\_y(\ensuremath{-}1)\^{}\{\ensuremath{\langle}p\_w(x), y\ensuremath{\rangle}\} is 1 if p\_w(x) = 0 and 0 otherwise, since a
nonzero linear functional is balanced. So the bias for w equals Pr\_x{[}p\_w(x) = 0{]} \ensuremath{\le} K/Q, because p\_w has at most K roots. \ensuremath{\blacksquare}

\textbf{Construction 3.4 (row multiset).} \ensuremath{\mathcal{C}}\_\{Q,K\} := \ensuremath{\mathcal{A}}\_\{Q,K\} \ensuremath{\uplus} (\ensuremath{\delta}\ensuremath{_{1}}, \ldots, \ensuremath{\delta}\_K), so R = Q\ensuremath{^{2}} + K. Then bias(\ensuremath{\mathcal{C}}\_\{Q,K\}) \ensuremath{\le} 2K/Q. Indeed, for w \ensuremath{\ne} 0 the signed sum has absolute value at most QK + K, and (QK + K)Q \ensuremath{\le} 2K(Q\ensuremath{^{2}} + K).

\subsection{4.3 The degree-t one-hot tensor code}\label{the-degree-t-one-hot-tensor-code}

\textbf{Data.} K \ensuremath{\ge} 1, t \ensuremath{\ge} 1, and a multiset \ensuremath{\mathcal{C}} = (c\ensuremath{_{1}}, \ldots, c\_R) \ensuremath{\subseteq} F\^{}K. Let l\_j(x) = \ensuremath{\langle}c\_j, x\ensuremath{\rangle}.

\begin{itemize}
\item
  A \emph{position} is \ensuremath{\pi} = (j\ensuremath{_{1}}, \ldots, j\_t) \ensuremath{\in} {[}R{]}\ensuremath{^{t}}, with order and repetitions allowed, so there are R\ensuremath{^{t}} positions.
\item
  \ensuremath{\tau}\_\ensuremath{\pi} : F\^{}K \ensuremath{\to} F\ensuremath{^{t}} is the linear map \ensuremath{\tau}\_\ensuremath{\pi}(x) = (l\_\{j\ensuremath{_{1}}\}(x), \ldots, l\_\{j\_t\}(x)).
\item
  Coordinates are pairs (\ensuremath{\pi}, a) with a \ensuremath{\in} F\ensuremath{^{t}}, so the length is N\ensuremath{_{0}} = R\ensuremath{^{t}}2\ensuremath{^{t}} = (2R)\ensuremath{^{t}}. The \emph{block} of \ensuremath{\pi} is \{(\ensuremath{\pi}, a) : a \ensuremath{\in} F\ensuremath{^{t}}\}.
\item
  \textbf{One-hot vectors:} v\_x(\ensuremath{\pi}, a) = {[}\ensuremath{\tau}\_\ensuremath{\pi}(x) = a{]} for x \ensuremath{\in} F\^{}K.
\item
  \textbf{Pushforward:} for f : F\^{}K \ensuremath{\to} F, M(f) := \ensuremath{\Sigma}\_x f(x) v\_x. On the block of \ensuremath{\pi}, M(f)(\ensuremath{\pi}, a) = \ensuremath{\Sigma}\_\{x : \ensuremath{\tau}\_\ensuremath{\pi} x = a\} f(x) = (\ensuremath{\tau}\_\ensuremath{\pi})\_* f (a), the mod-2 pushforward. Therefore

  wt(M(f)) = \ensuremath{\Sigma}\_\{\ensuremath{\pi}\ensuremath{\in}{[}R{]}\ensuremath{^{t}}\} \textbar(\ensuremath{\tau}\_\ensuremath{\pi})\_* f\textbar. (3.1)

  The pushforward satisfies the adjunction \ensuremath{\langle}(\ensuremath{\tau}\_\ensuremath{\pi})\_* f, g\ensuremath{\rangle} = \ensuremath{\langle}f, g\ensuremath{\circ}\ensuremath{\tau}\_\ensuremath{\pi}\ensuremath{\rangle} for every g : F\ensuremath{^{t}} \ensuremath{\to} F. (3.2)
\item
  \textbf{Code and centre:} C\_gad := span\{v\_x + v\ensuremath{_{0}} : x \ensuremath{\in} F\^{}K\}, with centre s\_gad := v\ensuremath{_{0}}.
\end{itemize}

\textbf{Lemma 3.5.} C\_gad = \{M(f) : f even\} and v\ensuremath{_{0}} + C\_gad = \{M(f) : f odd\}.

\emph{Proof.} \ensuremath{\Sigma}\_\{x\ensuremath{\in}B\}(v\_x + v\ensuremath{_{0}}) = \ensuremath{\Sigma}\_\{x\ensuremath{\in}B\} v\_x + \textbar B\textbar v\ensuremath{_{0}}. If \textbar B\textbar{} is even this is M(1\_B) with 1\_B even. If \textbar B\textbar{} is odd it is M(1\_B + 1\_\{0\}), and 1\_B + 1\_\{0\} is even. Conversely,
for f even, M(f) = \ensuremath{\Sigma}\_\{x\ensuremath{\in}supp f\}(v\_x + v\ensuremath{_{0}}). Finally v\ensuremath{_{0}} + M(f) = M(f + 1\_\{0\}), and f \ensuremath{\mapsto} f + 1\_\{0\} swaps even and odd. \ensuremath{\blacksquare}

\textbf{Fact 3.6 (multilinear degree).} Every \ensuremath{\varphi} : F\^{}d \ensuremath{\to} F has a unique multilinear expansion \ensuremath{\varphi} = \ensuremath{\Sigma}\_S \ensuremath{\lambda}\_S z\^{}S (Möbius inversion), and deg \ensuremath{\varphi} := max\{\textbar S\textbar{} : \ensuremath{\lambda}\_S \ensuremath{\ne} 0\}. RM(r, d) := \{\ensuremath{\varphi} : deg \ensuremath{\varphi} \ensuremath{\le} r\} has dimension
\ensuremath{\Sigma}\_\{j\ensuremath{\le}r\} C(d, j). A product of j affine functions of z has degree at most j (expand and use z\_k\ensuremath{^{2}} = z\_k). Hence deg(g\ensuremath{\circ}\ensuremath{\tau}) \ensuremath{\le} deg g for linear \ensuremath{\tau}. Every function on F\ensuremath{^{t}} lies in RM(t, t).

\textbf{Lemma 3.7 (polynomially many generators).} C\_gad = span\{v\_x + v\ensuremath{_{0}} : 1 \ensuremath{\le} \textbar x\textbar{} \ensuremath{\le} t\}, which is P = \ensuremath{\Sigma}\_\{j=1\}\^{}\{min(t,K)\} C(K, j) \ensuremath{\le} (K+1)\ensuremath{^{t}} generators, each computable in time O(N\ensuremath{_{0}} \ensuremath{\cdot} t \ensuremath{\cdot} K).

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  v\_x(\ensuremath{\pi}, a) = \ensuremath{\Pi}\_\{s=1\}\^{}t (l\_\{j\_s\}(x) + a\_s + 1) is a product of t affine functions of x, so by Fact 3.6 v\_x(\ensuremath{\pi}, a) = \ensuremath{\Sigma}\_\{\textbar S\textbar\ensuremath{\le}t\} \ensuremath{\lambda}\_\{\ensuremath{\pi},a,S\} x\^{}S. Hence M(f)(\ensuremath{\pi}, a) = \ensuremath{\Sigma}\_\{\textbar S\textbar\ensuremath{\le}t\} \ensuremath{\lambda}\_\{\ensuremath{\pi},a,S\}
  m\_S(f), where m\_S(f) := \ensuremath{\langle}f, x\^{}S\ensuremath{\rangle}.
\item
  For f even, m\_\ensuremath{\emptyset}(f) = \textbar f\textbar{} mod 2 = 0. So M(f) = \ensuremath{\Phi}(m(f)) for a linear map \ensuremath{\Phi}, where m(f) := (m\_S(f))\_\{1\ensuremath{\le}\textbar S\textbar\ensuremath{\le}t\} \ensuremath{\in} F\^{}P.
\item
  For f\_x := 1\_\{x\} + 1\_\{0\} with 1 \ensuremath{\le} \textbar x\textbar{} \ensuremath{\le} t, m\_S(f\_x) = {[}S \ensuremath{\subseteq} supp x{]}. The matrix {[}S \ensuremath{\subseteq} T{]} is unitriangular in any linear extension of \ensuremath{\subseteq}, hence invertible, so \{m(f\_x)\} is a basis of F\^{}P.
\item
  For any even f write m(f) = \ensuremath{\Sigma}\_x \ensuremath{\lambda}\_x m(f\_x). Then M(f) = \ensuremath{\Sigma}\_x \ensuremath{\lambda}\_x M(f\_x) lies in the span of the P generators. The reverse inclusion is trivial. \ensuremath{\blacksquare}
\end{enumerate}

\subsection{4.4 Lemma A: the exact coset floor}\label{lemma-a-the-exact-coset-floor}

\textbf{Lemma A.} Every v \ensuremath{\in} v\ensuremath{_{0}} + C\_gad has wt(v) \ensuremath{\ge} R\ensuremath{^{t}}. For every x \ensuremath{\in} F\^{}K, v\_x \ensuremath{\in} v\ensuremath{_{0}} + C\_gad and wt(v\_x) = R\ensuremath{^{t}}.

\emph{Proof.} By Lemma 3.5, v = M(f) with f odd. On the block of \ensuremath{\pi}, \ensuremath{\Sigma}\_a (\ensuremath{\tau}\_\ensuremath{\pi})\emph{* f(a) = \ensuremath{\Sigma}\_x f(x) = 1 mod 2, so every block of v is nonzero and (3.1) gives wt(v) \ensuremath{\ge} R\ensuremath{^{t}}. Also v\_x = M(1}\{x\}) with 1\_\{x\} odd, so v\_x lies in the
coset, and it has exactly one 1 in each block. \ensuremath{\blacksquare}

This needs no assumption on \ensuremath{\mathcal{C}}.

\subsection{4.5 Lemma B: the minimum distance}\label{lemma-b-the-minimum-distance}

\textbf{F1 (Reed--Muller duality).} For 0 \ensuremath{\le} r \ensuremath{\le} d \ensuremath{-} 1, RM(r, d)\^{}\ensuremath{\perp} = RM(d \ensuremath{-} r \ensuremath{-} 1, d).

\emph{Proof.} For monomials z\^{}A, z\^{}B with \textbar A\textbar{} \ensuremath{\le} r and \textbar B\textbar{} \ensuremath{\le} d \ensuremath{-} r \ensuremath{-} 1, the product is z\^{}\{A\ensuremath{\cup}B\} with \textbar A\ensuremath{\cup}B\textbar{} \ensuremath{\le} d \ensuremath{-} 1, and \ensuremath{\Sigma}\_z z\^{}S = 2\^{}\{d\ensuremath{-}\textbar S\textbar\} \ensuremath{\equiv} 0 mod 2 for
\textbar S\textbar{} \textless{} d.~So the two codes are orthogonal. Their dimensions add to \ensuremath{\Sigma}\_\{j\ensuremath{\le}r\} C(d,j) + \ensuremath{\Sigma}\_\{j\ensuremath{\ge}r+1\} C(d,j) = 2\^{}d, so they are a dual pair. \ensuremath{\blacksquare}

\textbf{F2 (RM minimum weight).} A nonzero \ensuremath{\varphi} : F\^{}d \ensuremath{\to} F with deg \ensuremath{\varphi} \ensuremath{\le} r has \textbar \ensuremath{\varphi}\textbar{} \ensuremath{\ge} 2\^{}\{d\ensuremath{-}r\}.

\emph{Proof.} Induction on d.~Write \ensuremath{\varphi} = \ensuremath{\varphi}\ensuremath{_{0}}(z\ensuremath{'}) + z\_d \ensuremath{\varphi}\ensuremath{_{1}}(z\ensuremath{'}), with restrictions \ensuremath{\varphi}(\ensuremath{\cdot},0) = \ensuremath{\varphi}\ensuremath{_{0}} and \ensuremath{\varphi}(\ensuremath{\cdot},1) = \ensuremath{\varphi}\ensuremath{_{0}} + \ensuremath{\varphi}\ensuremath{_{1}}, both of degree at most r. If both are nonzero, each has at least 2\^{}\{d\ensuremath{-}1\ensuremath{-}r\} ones. If one is 0, the other equals \ensuremath{\varphi}\ensuremath{_{1}} \ensuremath{\ne} 0,
which has degree at most r \ensuremath{-} 1 and so at least 2\^{}\{d\ensuremath{-}r\} ones. \ensuremath{\blacksquare}

Together: if F \ensuremath{\perp} RM(e\ensuremath{-}1, t) with 1 \ensuremath{\le} e \ensuremath{\le} t, then F \ensuremath{\in} RM(t\ensuremath{-}e, t), so F \ensuremath{\ne} 0 implies \textbar F\textbar{} \ensuremath{\ge} 2\ensuremath{^{e}}.

\textbf{F3 (alternating forms).} Let \ensuremath{\Psi} : (F\textsuperscript{K)}m \ensuremath{\to} F be m-linear, symmetric and alternating (\ensuremath{\Psi} = 0 whenever two arguments are equal). If \ensuremath{\Psi} \ensuremath{\ne} 0, its radical Rad \ensuremath{\Psi} := \{r : \ensuremath{\Psi}(r, y\ensuremath{_{2}}, \ldots, y\_m) = 0 for all y\_i\} is a linear
subspace of codimension at least m. For any r, \ensuremath{\Psi}(r, \ensuremath{\cdot}, \ldots, \ensuremath{\cdot}) is again symmetric and alternating, and it is nonzero iff r \ensuremath{\notin} Rad \ensuremath{\Psi}.

\emph{Proof.} Pick y\ensuremath{_{1}}, \ldots, y\_m with \ensuremath{\Psi}(y\ensuremath{_{1}}, \ldots, y\_m) = 1. Suppose z = \ensuremath{\Sigma} \ensuremath{\lambda}\_s y\_s \ensuremath{\in} Rad \ensuremath{\Psi} with some \ensuremath{\lambda}\_k = 1. Then 0 = \ensuremath{\Psi}(z, y\ensuremath{_{1}}, \ldots, \^{y}\_k, \ldots, y\_m) = \ensuremath{\Sigma}\_s \ensuremath{\lambda}\_s \ensuremath{\Psi}(y\_s, y\ensuremath{_{1}}, \ldots, \^{y}\_k, \ldots, y\_m) = \ensuremath{\Psi}(y\ensuremath{_{1}}, \ldots, y\_m) =
1, because every s \ensuremath{\ne} k gives a repeated argument. This contradiction shows that the y\_s are linearly independent and span\{y\_s\} \ensuremath{\cap} Rad \ensuremath{\Psi} = \{0\}. So dim Rad \ensuremath{\Psi} \ensuremath{\le} K \ensuremath{-} m. \ensuremath{\blacksquare}

\textbf{Constants.} For 0 \ensuremath{\le} \ensuremath{\varepsilon} \ensuremath{\le} 1/2 and 1 \ensuremath{\le} e \ensuremath{\le} t let P\_e(\ensuremath{\varepsilon}) := \ensuremath{\Pi}\_\{i=1\}\^{}e (1 \ensuremath{-} 2\^{}\{\ensuremath{-}i\} \ensuremath{-} \ensuremath{\varepsilon}), B\ensuremath{_{1}}(\ensuremath{\varepsilon}, t) := 2(1 \ensuremath{-} ((1+\ensuremath{\varepsilon})/2)\ensuremath{^{t}}), and B\_e(\ensuremath{\varepsilon}, t) := 2\ensuremath{^{e}}(1 \ensuremath{-} (1 \ensuremath{-} P\_e(\ensuremath{\varepsilon}))\^{}\{\ensuremath{\lfloor}t/e\ensuremath{\rfloor}\}) for e \ensuremath{\ge} 2.

\textbf{Lemma B.} Let bias(\ensuremath{\mathcal{C}}) \ensuremath{\le} \ensuremath{\varepsilon} \ensuremath{\le} 1/2, let c \ensuremath{\in} C\_gad be nonzero, and let f be any even function with M(f) = c.~Let e = e(f) := min\{\textbar S\textbar{} : \ensuremath{\langle}f, x\^{}S\ensuremath{\rangle} = 1\}. Then 1 \ensuremath{\le} e \ensuremath{\le} t and wt(c) \ensuremath{\ge} R\ensuremath{^{t}} \ensuremath{\cdot} B\_e(\ensuremath{\varepsilon}, t). In particular wt(c)
\ensuremath{\ge} R\ensuremath{^{t}} \ensuremath{\cdot} min\_\{1\ensuremath{\le}e\ensuremath{\le}t\} B\_e(\ensuremath{\varepsilon}, t).

\emph{Proof.} Write F\_\ensuremath{\pi} := (\ensuremath{\tau}\_\ensuremath{\pi})\_* f.

\emph{Step 0 (1 \ensuremath{\le} e \ensuremath{\le} t).} e \ensuremath{\ge} 1 because \ensuremath{\langle}f, 1\ensuremath{\rangle} = \textbar f\textbar{} mod 2 = 0. Since c \ensuremath{\ne} 0, some block has F\_\ensuremath{\pi}(u) = 1 for some u. By (3.2), \ensuremath{\langle}f, 1\_u\ensuremath{\circ}\ensuremath{\tau}\_\ensuremath{\pi}\ensuremath{\rangle} = \ensuremath{\langle}F\_\ensuremath{\pi}, 1\_u\ensuremath{\rangle} = 1, and deg(1\_u\ensuremath{\circ}\ensuremath{\tau}\_\ensuremath{\pi}) \ensuremath{\le} t by Fact 3.6. So e \ensuremath{\le} t.

\emph{Step 1 (nonzero blocks are heavy).} For g \ensuremath{\in} RM(e\ensuremath{-}1, t), g\ensuremath{\circ}\ensuremath{\tau}\_\ensuremath{\pi} \ensuremath{\in} RM(e\ensuremath{-}1, K), so \ensuremath{\langle}F\_\ensuremath{\pi}, g\ensuremath{\rangle} = \ensuremath{\langle}f, g\ensuremath{\circ}\ensuremath{\tau}\_\ensuremath{\pi}\ensuremath{\rangle} = 0 by (3.2) and the choice of e. Hence F\_\ensuremath{\pi} \ensuremath{\perp} RM(e\ensuremath{-}1, t), and by F1--F2, F\_\ensuremath{\pi} \ensuremath{\ne} 0 implies \textbar F\_\ensuremath{\pi}\textbar{} \ensuremath{\ge} 2\ensuremath{^{e}}, for every
position \ensuremath{\pi}.

\emph{Step 2 (the form \ensuremath{\Psi}).} Define \ensuremath{\Psi}(r\ensuremath{_{1}}, \ldots, r\_e) := \ensuremath{\Sigma}\_x f(x) \ensuremath{\Pi}\_\{s=1\}\^{}e \ensuremath{\langle}r\_s, x\ensuremath{\rangle} mod 2. It is e-linear and symmetric. It is alternating for e \ensuremath{\ge} 2: if r\ensuremath{_{1}} = r\ensuremath{_{2}} then \ensuremath{\langle}r\ensuremath{_{1}},x\ensuremath{\rangle}\ensuremath{^{2}} = \ensuremath{\langle}r\ensuremath{_{1}},x\ensuremath{\rangle}, so the summand is f times a product of e \ensuremath{-} 1
linear forms, a function of degree at most e \ensuremath{-} 1, which is orthogonal to f.~It is nonzero, since some S = \{s\ensuremath{_{1}}, \ldots, s\_e\} has \ensuremath{\langle}f, x\^{}S\ensuremath{\rangle} = 1 and \ensuremath{\Psi}(\ensuremath{\delta}\_\{s\ensuremath{_{1}}\}, \ldots, \ensuremath{\delta}\_\{s\_e\}) = \ensuremath{\langle}f, x\^{}S\ensuremath{\rangle}. For an e-subset S = \{s\ensuremath{_{1}} \textless{}
\ldots{} \textless{} s\_e\} \ensuremath{\subseteq} {[}t{]}, (u\^{}S\ensuremath{\circ}\ensuremath{\tau}\_\ensuremath{\pi})(x) = \ensuremath{\Pi}\_\{s\ensuremath{\in}S\} l\_\{j\_s\}(x), so by (3.2) \ensuremath{\langle}F\_\ensuremath{\pi}, u\^{}S\ensuremath{\rangle} = \ensuremath{\Psi}(c\_\{j\_\{s\ensuremath{_{1}}\}\}, \ldots, c\_\{j\_\{s\_e\}\}). Hence F\_\ensuremath{\pi} \ensuremath{\ne} 0 whenever \ensuremath{\Psi} is nonzero on (c\_\{j\_s\})\_\{s\ensuremath{\in}S\} for some
e-subset S.

\emph{Step 3 (a uniform position).} For \ensuremath{\pi} uniform in {[}R{]}\ensuremath{^{t}}, the r\_s := c\_\{j\_s\} are i.i.d. \textasciitilde{} \ensuremath{\mathcal{C}}.

\begin{itemize}
\tightlist
\item
  \emph{Case e = 1.} \ensuremath{\Psi}(r) = \ensuremath{\langle}r, w\ensuremath{\rangle} with w = \ensuremath{\Sigma}\_x f(x)x \ensuremath{\ne} 0. For each s, Pr{[}\ensuremath{\langle}r\_s, w\ensuremath{\rangle} = 0{]} = (1 + E(\ensuremath{-}1)\^{}\{\ensuremath{\langle}w,r\ensuremath{\rangle}\})/2 \ensuremath{\le} (1+\ensuremath{\varepsilon})/2. By independence Pr{[}F\_\ensuremath{\pi} \ensuremath{\ne} 0{]} \ensuremath{\ge} 1 \ensuremath{-} ((1+\ensuremath{\varepsilon})/2)\ensuremath{^{t}}, and \textbar F\_\ensuremath{\pi}\textbar{} \ensuremath{\ge} 2 when F\_\ensuremath{\pi} \ensuremath{\ne} 0. So
  E\_\ensuremath{\pi}\textbar F\_\ensuremath{\pi}\textbar{} \ensuremath{\ge} B\ensuremath{_{1}}(\ensuremath{\varepsilon}, t).
\item
  \emph{Case e \ensuremath{\ge} 2.} For one e-subset, set \ensuremath{\Psi}\ensuremath{_{1}} := \ensuremath{\Psi} and \ensuremath{\Psi}\_\{s+1\} := \ensuremath{\Psi}\_s(r\_s, \ensuremath{\cdot}, \ldots, \ensuremath{\cdot}). Each \ensuremath{\Psi}\_s is symmetric and alternating of arity e \ensuremath{-} s + 1, and \ensuremath{\Psi}\_\{s+1\} \ensuremath{\ne} 0 iff r\_s \ensuremath{\notin} Rad \ensuremath{\Psi}\_s (F3). Conditioned on r\ensuremath{_{1}}, \ldots, r\_\{s\ensuremath{-}1\}
  with \ensuremath{\Psi}\_s \ensuremath{\ne} 0, r\_s is still \textasciitilde{} \ensuremath{\mathcal{C}}, so by F3 and Lemma 3.1 Pr{[}r\_s \ensuremath{\notin} Rad \ensuremath{\Psi}\_s{]} \ensuremath{\ge} 1 \ensuremath{-} 2\^{}\{\ensuremath{-}(e\ensuremath{-}s+1)\} \ensuremath{-} \ensuremath{\varepsilon}. Multiplying, Pr{[}\ensuremath{\Psi}(r\ensuremath{_{1}}, \ldots, r\_e) \ensuremath{\ne} 0{]} \ensuremath{\ge} \ensuremath{\Pi}\_\{i=1\}\^{}e (1 \ensuremath{-} 2\^{}\{\ensuremath{-}i\} \ensuremath{-} \ensuremath{\varepsilon}) = P\_e(\ensuremath{\varepsilon}). Take q = \ensuremath{\lfloor}t/e\ensuremath{\rfloor}
  pairwise disjoint e-subsets of {[}t{]}. The corresponding events depend on disjoint sets of independent variables, so they are independent, each failing with probability at most 1 \ensuremath{-} P\_e(\ensuremath{\varepsilon}). So Pr{[}F\_\ensuremath{\pi} \ensuremath{\ne} 0{]} \ensuremath{\ge} 1 \ensuremath{-} (1 \ensuremath{-} P\_e(\ensuremath{\varepsilon}))\^{}q,
  and with Step 1, E\_\ensuremath{\pi}\textbar F\_\ensuremath{\pi}\textbar{} \ensuremath{\ge} B\_e(\ensuremath{\varepsilon}, t).
\end{itemize}

\emph{Step 4 (averaging).} By (3.1), wt(c) = \ensuremath{\Sigma}\_\ensuremath{\pi} \textbar F\_\ensuremath{\pi}\textbar{} = R\ensuremath{^{t}} \ensuremath{\cdot} E\_\ensuremath{\pi}\textbar F\_\ensuremath{\pi}\textbar{} \ensuremath{\ge} R\ensuremath{^{t}} \ensuremath{\cdot} B\_e(\ensuremath{\varepsilon}, t). \ensuremath{\blacksquare}

\textbf{Corollary B\ensuremath{'}.} Let \ensuremath{\theta} := 65/128 = (1 + 1/64)/2. If bias(\ensuremath{\mathcal{C}}) \ensuremath{\le} 1/64 and t \ensuremath{\ge} 4, every nonzero c \ensuremath{\in} C\_gad has wt(c) \ensuremath{\ge} D\ensuremath{_{0}} := 2(1 \ensuremath{-} \ensuremath{\theta}\ensuremath{^{t}})R\ensuremath{^{t}}.

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Monotonicity in \ensuremath{\varepsilon}.} Each B\_e(\ensuremath{\varepsilon}, t) is non-increasing in \ensuremath{\varepsilon} \ensuremath{\in} {[}0, 1/2{]}, since P\_e is a product of nonnegative non-increasing factors. So Lemma B gives wt(c) \ensuremath{\ge} R\ensuremath{^{t}} min\_e B\_e(1/64, t) for any bias at most 1/64.
\item
  \emph{The e \ensuremath{\ge} 2 terms are at least 2.} For e = 2, P\ensuremath{_{2}} = (31/64)(47/64) = 1457/4096 and \ensuremath{\lfloor}t/2\ensuremath{\rfloor} \ensuremath{\ge} 2 for t \ensuremath{\ge} 4, so B\ensuremath{_{2}} \ensuremath{\ge} 4(1 \ensuremath{-} (2639/4096)\ensuremath{^{2}}) = 9812895/4194304 \ensuremath{\approx} 2.3396. For 3 \ensuremath{\le} e \ensuremath{\le} t, \ensuremath{\lfloor}t/e\ensuremath{\rfloor} \ensuremath{\ge} 1 gives B\_e \ensuremath{\ge} 2\ensuremath{^{e}}P\_e, and the ratio
  2\^{}\{e+1\}P\_\{e+1\}/(2\ensuremath{^{e}}P\_e) = 2(1 \ensuremath{-} 2\^{}\{\ensuremath{-}(e+1)\} \ensuremath{-} 1/64) exceeds 1, so 2\ensuremath{^{e}}P\_e \ensuremath{\ge} 8P\ensuremath{_{3}} = 80135/32768 \ensuremath{\approx} 2.4455.
\item
  \emph{The e = 1 term is the minimum.} B\ensuremath{_{1}}(1/64, t) = 2(1 \ensuremath{-} \ensuremath{\theta}\ensuremath{^{t}}) \textless{} 2 \ensuremath{\le} B\_e for every e \ensuremath{\ge} 2, so the minimum is B\ensuremath{_{1}}(1/64, t), and R\ensuremath{^{t}}\ensuremath{\cdot}B\ensuremath{_{1}} = D\ensuremath{_{0}}. \ensuremath{\blacksquare}
\end{enumerate}

\textbf{Remark (t \ensuremath{\ge} 4 is needed by this argument).} For t \ensuremath{\in} \{2, 3\} only one e = 2 block exists. Then B\ensuremath{_{2}}(1/64, t) = 4P\ensuremath{_{2}} \ensuremath{\approx} 1.4229, which is below B\ensuremath{_{1}}(1/64, 3) \ensuremath{\approx} 1.7381 and B\ensuremath{_{1}}(1/64, 2) \ensuremath{\approx} 1.4843. So t \ensuremath{\ge} 4 is necessary for this proof technique,
not just a convenience.

\subsection{4.6 Read-out and the reduction}\label{read-out-and-the-reduction}

\textbf{Read-out.} Assume \ensuremath{\mathcal{C}} contains the unit vectors, as rows c\_\{j(k)\} = \ensuremath{\delta}\_k. Let \ensuremath{\pi}\_k := (j(k), \ldots, j(k)) and define T\_L : F\^{}\{N\ensuremath{_{0}}\} \ensuremath{\to} F\^{}K by (T\_L v)\_k := v(\ensuremath{\pi}\_k, (1, \ldots, 1)). It is linear, being a coordinate
projection. Since v\_x(\ensuremath{\pi}\_k, 1\ensuremath{^{t}}) = {[}(x\_k, \ldots, x\_k) = 1\ensuremath{^{t}}{]} = x\_k, we get \textbf{T\_L v\_x = x} for all x, and T\_L v\ensuremath{_{0}} = 0.

\textbf{Constants fixed by \ensuremath{\alpha} = a/b.} \ensuremath{\varepsilon}\ensuremath{_{0}} = 1/64 and \ensuremath{\theta} = 65/128. t = t(\ensuremath{\alpha}) := max(4, min\{t\ensuremath{'} \ensuremath{\ge} 1 : \ensuremath{\theta}\^{}\{t\ensuremath{'}\} \textless{} (2a \ensuremath{-} b)/(2a)\}), which exists because 0 \textless{} \ensuremath{\theta} \textless{} 1 and (2a \ensuremath{-} b)/(2a) \textgreater{} 0. Put B* := 2(1 \ensuremath{-}
\ensuremath{\theta}\ensuremath{^{t}}), \ensuremath{\beta} := 1/B*, and \ensuremath{\gamma} := \ensuremath{\alpha}B* \ensuremath{-} 1. The inequality \ensuremath{\theta}\ensuremath{^{t}} \textless{} (2a\ensuremath{-}b)/(2a) is equivalent to 2a(1 \ensuremath{-} \ensuremath{\theta}\ensuremath{^{t}}) \textgreater{} b, that is \ensuremath{\alpha}B* \textgreater{} 1. Hence \textbf{\ensuremath{\beta} \textless{} \ensuremath{\alpha} and \ensuremath{\gamma} \textgreater{} 0}.

\textbf{The map \ensuremath{\Phi} on a CRP* instance (H, \ensuremath{\rho})}, with H \ensuremath{\in} F\^{}\{k\ensuremath{\times}K\}, k \ensuremath{\ge} 1, 0 \ensuremath{\le} \ensuremath{\rho} \ensuremath{\le} K:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \ensuremath{\mu} be minimal with Q := 2\^{}\ensuremath{\mu} \ensuremath{\ge} max(128K, (K+1)/\ensuremath{\gamma}). Construct F\_Q (Lemma 3.2) and \ensuremath{\mathcal{C}} = \ensuremath{\mathcal{C}}\_\{Q,K\} (Construction 3.4). Then R = Q\ensuremath{^{2}} + K and bias(\ensuremath{\mathcal{C}}) \ensuremath{\le} 2K/Q \ensuremath{\le} 1/64.
\item
  Build v\_x for \textbar x\textbar{} \ensuremath{\le} t, the generators g\_x := v\_x + v\ensuremath{_{0}} for 1 \ensuremath{\le} \textbar x\textbar{} \ensuremath{\le} t (Lemma 3.7), and T\_L.
\item
  Output the \ensuremath{\alpha}-LDCP instance (G, s, \ensuremath{\ell}, T), where the ambient length is N\ensuremath{_{0}} + K, with vectors written (v\ensuremath{_{1}}, p), v\ensuremath{_{1}} \ensuremath{\in} F\^{}\{N\ensuremath{_{0}}\}, p \ensuremath{\in} F\^{}K:

  \begin{itemize}
  \tightlist
  \item
    \textbf{G} has columns (g\_x, T\_L g\_x) for 1 \ensuremath{\le} \textbar x\textbar{} \ensuremath{\le} t. So C := col(G) = \{(c, T\_L c) : c \ensuremath{\in} C\_gad\} by Lemma 3.7.
  \item
    \textbf{s} := (v\ensuremath{_{0}}, 0).
  \item
    \textbf{T} := {[}0\_\{k\ensuremath{\times}N\ensuremath{_{0}}\} \textbar{} H{]}, so T(v\ensuremath{_{1}}, p) = Hp.
  \item
    \textbf{W} := R\ensuremath{^{t}} + \ensuremath{\rho} and \textbf{\ensuremath{\ell}} := \ensuremath{\lceil}b(W+1)/a\ensuremath{\rceil} \ensuremath{-} 1.
  \end{itemize}
\end{enumerate}

Since T\_L v\ensuremath{_{0}} = 0, the coset is

s + C = \{(v\ensuremath{_{0}} + c, T\_L c)\} = \{(v\ensuremath{_{1}}, T\_L v\ensuremath{_{1}}) : v\ensuremath{_{1}} \ensuremath{\in} v\ensuremath{_{0}} + C\_gad\}. (7.1)

\textbf{Lemma 7.1 (threshold).} \ensuremath{\ell} is the largest integer with a\ensuremath{\ell} \textless{} b(W+1). Consequently (i) bW \textless{} a\ensuremath{\ell}; (ii) a\ensuremath{\ell} \textless{} b(W+1); (iii) 1 \ensuremath{\le} \ensuremath{\ell} \textless{} D\ensuremath{_{0}} := B*R\ensuremath{^{t}}.

\emph{Proof.} (ii) is the definition of \ensuremath{\ell}. Maximality gives a(\ensuremath{\ell}+1) \ensuremath{\ge} b(W+1), so a\ensuremath{\ell} \ensuremath{\ge} bW + (b \ensuremath{-} a) \textgreater{} bW because b \textgreater{} a. This is (i). From (i), \ensuremath{\ell} \textgreater{} bW/a \textgreater{} W \ensuremath{\ge} R\ensuremath{^{t}} \ensuremath{\ge} 1. For the upper bound, R \ensuremath{\ge}
Q\ensuremath{^{2}} \ensuremath{\ge} Q, so \ensuremath{\gamma}R\ensuremath{^{t}} \ensuremath{\ge} \ensuremath{\gamma}Q \ensuremath{\ge} K + 1 \ensuremath{\ge} \ensuremath{\rho} + 1. Hence W + 1 = R\ensuremath{^{t}} + \ensuremath{\rho} + 1 \ensuremath{\le} (1 + \ensuremath{\gamma})R\ensuremath{^{t}} = \ensuremath{\alpha}B*R\ensuremath{^{t}} = \ensuremath{\alpha}D\ensuremath{_{0}}, and \ensuremath{\ell} \textless{} (W+1)/\ensuremath{\alpha} \ensuremath{\le} D\ensuremath{_{0}}. \ensuremath{\blacksquare}

\textbf{Theorem 7.2.} For every CRP* instance, \ensuremath{\Phi}(H, \ensuremath{\rho}) satisfies condition (1). Moreover \ensuremath{\Phi}(H, \ensuremath{\rho}) \ensuremath{\in} \ensuremath{\alpha}-LDCP \ensuremath{\iff} (H, \ensuremath{\rho}) \ensuremath{\in} CRP*.

\emph{Proof.}

\emph{Condition (1), always.} A nonzero codeword is (c, T\_L c) with c \ensuremath{\in} C\_gad, and c \ensuremath{\ne} 0 because c = 0 forces T\_L c = 0. By Corollary B\ensuremath{'} and Lemma 7.1(iii), wt((c, T\_L c)) \ensuremath{\ge} wt(c) \ensuremath{\ge} D\ensuremath{_{0}} \textgreater{} \ensuremath{\ell}.

\emph{YES \ensuremath{\Rightarrow} condition (2).} Let u \ensuremath{\in} F\ensuremath{^{k}} and pick e \ensuremath{\in} F\^{}K with He = u and \textbar e\textbar{} \ensuremath{\le} \ensuremath{\rho}. By (7.1) and Lemma A, v := (v\_e, T\_L v\_e) = (v\_e, e) lies in s + C, with Tv = He = u and wt(v) = R\ensuremath{^{t}} + \textbar e\textbar{} \ensuremath{\le} W. Then
b\ensuremath{\cdot}wt(v) \ensuremath{\le} bW \ensuremath{\le} a\ensuremath{\ell} by Lemma 7.1(i).

\emph{NO \ensuremath{\Rightarrow} condition (2) fails.} Let u* \ensuremath{\in} F\ensuremath{^{k}} be such that every e with He = u* has \textbar e\textbar{} \ensuremath{\ge} \ensuremath{\rho} + 1. Take any v \ensuremath{\in} s + C with Tv = u*. By (7.1), v = (v\ensuremath{_{1}}, T\_L v\ensuremath{_{1}}) with v\ensuremath{_{1}} \ensuremath{\in} v\ensuremath{_{0}} + C\_gad. Put e := T\_L v\ensuremath{_{1}}, so He = Tv = u* and
\textbar e\textbar{} \ensuremath{\ge} \ensuremath{\rho} + 1. By Lemma A, wt(v\ensuremath{_{1}}) \ensuremath{\ge} R\ensuremath{^{t}}, so wt(v) \ensuremath{\ge} R\ensuremath{^{t}} + \ensuremath{\rho} + 1 = W + 1, and b\ensuremath{\cdot}wt(v) \ensuremath{\ge} b(W+1) \textgreater{} a\ensuremath{\ell} by Lemma 7.1(ii). So no admissible v exists for u*. \ensuremath{\blacksquare}

\textbf{Corollary 7.3 (hardness).} \ensuremath{\Phi}\ensuremath{\circ}\ensuremath{\nu} is a deterministic many-one reduction from COVRAD to \ensuremath{\alpha}-LDCP. It runs in polynomial time (\S{}4.7), so \ensuremath{\alpha}-LDCP is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-hard.

\subsection{4.7 Parameters, running time and membership}\label{parameters-running-time-and-membership}

\textbf{Choice of t(\ensuremath{\alpha}).} t(\ensuremath{\alpha}) is computed once from (a, b) by exact rational arithmetic and is a constant. Every a/b \ensuremath{\in} (1/2, 1) with b \ensuremath{\le} 12 gives t = 4 (\ensuremath{\beta} = 1/(2(1\ensuremath{-}\ensuremath{\theta}\ensuremath{^{4}})) \ensuremath{\approx} 0.5356). \ensuremath{\alpha} = 51/100 gives t = 6 and \ensuremath{\alpha} = 501/1000 gives t = 10. In
general t(\ensuremath{\alpha}) = max(4, \ensuremath{\lfloor}log(2\ensuremath{\alpha}/(2\ensuremath{\alpha}\ensuremath{-}1))/log(128/65)\ensuremath{\rfloor} + 1) = O(log(1/(2\ensuremath{\alpha}\ensuremath{-}1))). As t \ensuremath{\to} \ensuremath{\infty}, \ensuremath{\beta} \ensuremath{\to} 1/2, so every \ensuremath{\alpha} \textgreater{} 1/2 is reached.

\textbf{Sizes} (K is the length of the CRP* instance; constants depend only on \ensuremath{\alpha}).

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Quantity & Value & Size in K \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Field size Q & \textless{} 2\ensuremath{\cdot}max(128K, (K+1)/\ensuremath{\gamma}) & O\_\ensuremath{\alpha}(K), so \ensuremath{\mu} = O(log K) \\
Rows & R = Q\ensuremath{^{2}} + K & O\_\ensuremath{\alpha}(K\ensuremath{^{2}}) \\
Gadget length & N\ensuremath{_{0}} = (2R)\ensuremath{^{t}} & O\_\ensuremath{\alpha}(K\^{}\{2t\}) \\
Generators (columns of G) & P \ensuremath{\le} (K+1)\ensuremath{^{t}} & (K+1)\ensuremath{^{t}} \\
Instance length & N\ensuremath{_{0}} + K & O\_\ensuremath{\alpha}(K\^{}\{2t\}) \\
Threshold & \ensuremath{\ell} \ensuremath{\le} b(W+1)/a & O\_\ensuremath{\alpha}(K\^{}\{2t\}), so polynomial even in unary \\
\end{longtable}
}

The output matrix has \ensuremath{\Theta}(K\^{}\{2t\}) rows and \ensuremath{\Theta}(K\^{}t) columns, so \ensuremath{\Theta}(K\^{}\{3t\}) bits. All steps are deterministic: F\_Q in poly(Q); the AGHP rows in Q\ensuremath{^{2}}\ensuremath{\cdot}K bits with O(K) field multiplications each; each v\_x in one pass over the R\ensuremath{^{t}}
positions with O(t) table look-ups; G, s, T in (N\ensuremath{_{0}}+K)(P+1) + k(N\ensuremath{_{0}}+K) bits; \ensuremath{\ell} by O(1) arithmetic operations on O(log K)-bit numbers. For fixed \ensuremath{\alpha} the total is poly(K) of degree O(t(\ensuremath{\alpha})), and \ensuremath{\nu} is polynomial-time as well. The output code is
over F\ensuremath{_{2}}. The field F\_Q is used only internally, to compute the row multiset.

\textbf{Membership in \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}.} On input (G, s, \ensuremath{\ell}, T) with \ensuremath{\ell} in binary, the predicate

\ensuremath{\forall}x \ensuremath{\in} F\ensuremath{^{n}} \ensuremath{\forall}u \ensuremath{\in} F\ensuremath{^{k}} \ensuremath{\exists}x\ensuremath{'} \ensuremath{\in} F\ensuremath{^{n}} : {[}Gx = 0 \ensuremath{\vee} wt(Gx) \ensuremath{\ge} \ensuremath{\ell}{]} \ensuremath{\wedge} {[}b\ensuremath{\cdot}wt(s + Gx\ensuremath{'}) \ensuremath{\le} a\ensuremath{\cdot}\ensuremath{\ell} \ensuremath{\wedge} T(s + Gx\ensuremath{'}) = u{]}

has quantified strings of polynomial length and a polynomial-time checkable matrix. It is equivalent to (1) \ensuremath{\wedge} (2), since the first bracket does not depend on x\ensuremath{'} or u and the second does not depend on x. So \ensuremath{\alpha}-LDCP \ensuremath{\in} \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}, and with Corollary
7.3 it is \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-complete for every constant rational \ensuremath{\alpha} \ensuremath{\in} (1/2, 1). This proves \texttt{T1}.

\subsection{\texorpdfstring{4.8 Finite census and domain coverage (\texttt{C1})}{4.8 Finite census and domain coverage (C1)}}\label{finite-census-and-domain-coverage-c1}

\texttt{verification/census.py} (Python standard library only, well under a second) performs four groups of checks.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Constants.} Exact \texttt{Fraction} checks that for 4 \ensuremath{\le} t \ensuremath{\le} 40 every Lemma B term with e \ensuremath{\ge} 2 is at least 2 and the e = 1 term is below 2; the closed forms B\ensuremath{_{2}} \ensuremath{\ge} 9812895/4194304 and 8P\ensuremath{_{3}} = 80135/32768; and, for 24 values of \ensuremath{\alpha} in
  (1/2, 1) (all a/b with b \ensuremath{\le} 12 plus 51/100 and 501/1000), that the chosen t gives \ensuremath{\beta} \textless{} \ensuremath{\alpha}.
\item
  \textbf{Idealized gadget.} Rows equal to all of F\^{}K (bias 0), for (K, t) \ensuremath{\in} \{(2,2), (3,2), (3,3), (2,4), (3,4)\}. It checks coset minimum weight exactly R\ensuremath{^{t}}, every v\_x of weight R\ensuremath{^{t}}, the equality of spans in Lemma 3.7, minimum distance
  exactly 2(1 \ensuremath{-} 2\^{}\{\ensuremath{-}t\})R\ensuremath{^{t}}, the per-codeword Lemma B bound, and T\_L v\_x = x.
\item
  \textbf{AGHP instances.} Q \ensuremath{\in} \{8, 16\}, K \ensuremath{\in} \{2, 3\}, t \ensuremath{\in} \{2, 3\}, including one with unit rows appended: the deterministic irreducible-polynomial search, the exact bias, exhaustive minimum distance against the general Lemma B bound at
  the actual bias, and the coset floor.
\item
  \textbf{End to end.} Every parity-check matrix with K \ensuremath{\le} 3 columns and at most 2 rows (any rank) and every 0 \ensuremath{\le} \ensuremath{\rho} \ensuremath{\le} K + 1, 470 instances. Each is normalized by \ensuremath{\nu}, reduced by \ensuremath{\Phi}, decided by a generic brute-force \ensuremath{\alpha}-LDCP decider, and compared
  with the brute-force covering-radius answer. All 470 agree for \ensuremath{\alpha} = 3/4 (with t = 2) and for \ensuremath{\alpha} = 3/5 (with t = 4), and condition (1) holds on every output. Here the row multiset is idealized (all of F\^{}K repeated \ensuremath{\lambda} times, bias 0) because
  real parameters (t \ensuremath{\ge} 4, Q \ensuremath{\ge} 128K) give instances far too large to brute-force.
\end{enumerate}

\textbf{Domain-coverage argument.} The census does \emph{not} establish \texttt{T1} and is not used by the proof. It is a finite sanity check. It covers only the listed small parameters. In the end-to-end part it replaces the AGHP rows by
idealized zero-bias replicated rows, and its \ensuremath{\alpha} = 3/4 run uses t = 2, below the production value t \ensuremath{\ge} 4. The real AGHP multiset at bias 1/64 is never run end to end. Its bias and distance mechanics are exercised only at small Q (8 and 16).
The general-\ensuremath{\alpha} statement rests entirely on the written proofs of \S{}4.1--\S{}4.7.

\section{5. Limitations and Open Questions}\label{limitations-and-open-questions}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Hand-written proof, no formal verification.} \texttt{T1} is established by the analytical proof above. It has been checked by two independent blind automated referee reviews, which reported no blocking defects, but it has not been
  formalized in a proof assistant and has not been peer reviewed.
\item
  \textbf{The census is idealized.} See the domain-coverage argument in \S{}4.8. The end-to-end census uses idealized rows, with t = 2 for \ensuremath{\alpha} = 3/4 and t = 4 for \ensuremath{\alpha} = 3/5. The real small-bias construction at bias 1/64 is never run end to end.
\item
  \textbf{Minor script and notation issues.} The census script has two minor defects: a degenerate surrogate case and a non-strict assertion. The source notes also contain a transpose-notation slip. None affects the theorem or the proof as
  written here.
\item
  \textbf{Degree of the reduction.} The reduction is polynomial for each fixed \ensuremath{\alpha}, with degree O(t(\ensuremath{\alpha})) = O(log(1/(2\ensuremath{\alpha} \ensuremath{-} 1))) in the instance size. Optimality of t(\ensuremath{\alpha}), or of this degree, is not claimed.
\item
  \textbf{Range of \ensuremath{\alpha}.} Nothing is claimed for irrational \ensuremath{\alpha}, for \ensuremath{\alpha} \ensuremath{\le} 1/2, or for \ensuremath{\alpha} \ensuremath{\ge} 1.
\item
  \textbf{t \ensuremath{\ge} 4 is needed by this technique.} For t \ensuremath{\in} \{2, 3\} the e = 2 estimate in Lemma B is too weak (\S{}4.5 remark). Whether another argument reaches intermediate ratios with smaller t is not addressed.
\item
  \textbf{Novelty is incremental.} The ingredients are known. McLoughlin's and Micciancio's papers were consulted only at the level of their abstracts, and the forward-citation screen for related work was limited in depth. The question is
  months old, so a prior or concurrent proof of the same statement cannot be excluded.
\item
  \textbf{Open.} Whether the problem remains \ensuremath{\Pi}\ensuremath{_{2}}\ensuremath{^{p}}-hard at \ensuremath{\alpha} = 1/2 or below, and whether a non-uniform or promise-gap variant is easier, are not addressed here.
\end{enumerate}

\section{6. Provenance, Verification Summary, and References}\label{provenance-verification-summary-and-references}

\subsection{6.1 Provenance and review}\label{provenance-and-review}

The result was produced inside an automated research workflow. The proof was written by an AI proof-authoring step and then audited line by line by a second AI reviewer, and two independent blind automated referee reviews found no blocking
defects. The review status is therefore \texttt{internally-reviewed}. No human has reviewed the proof, and it has not been peer reviewed. \texttt{T1} relies on the analytical argument in \S{}4 and on McLoughlin's cited theorem. \texttt{C1}
relies on automated exact computation, and it supports \texttt{T1} only as sanity evidence.

\subsection{6.2 Verification summary}\label{verification-summary}

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Claim ID & Kind & Evidence method & Paper anchor \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{T1} & \texttt{theorem} & \texttt{analytical-proof} & \texttt{\#t1} \\
\texttt{C1} & \texttt{construction} & \texttt{exact-computation} & \texttt{\#c1} \\
\end{longtable}
}

\subsection{6.3 References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A. McLoughlin, ``The complexity of computing the covering radius of a code'', \emph{IEEE Transactions on Information Theory} 30(6):800--804, 1984 (consulted at abstract level; the only external theorem used).
\item
  V. Guruswami, D. Micciancio, O. Regev, ``The complexity of the covering radius problem'', \emph{Computational Complexity} 14, 2005.
\item
  D. Micciancio, ``Locally dense codes'', \emph{IEEE Conference on Computational Complexity (CCC)}, 2014, Theorem 2.
\item
  N. Alon, O. Goldreich, J. Håstad, R. Peralta, ``Simple constructions of almost k-wise independent random variables'', \emph{Random Structures \& Algorithms} 3(3), 1992 (the powering construction behind Lemma 3.3, re-proved here).
\item
  Hirahara and Ogitsuka, arXiv:2608.14975, \S{}1.4 (lattice analogue of the locally-dense recognition problem).
\item
  F. J. MacWilliams, N. J. A. Sloane, \emph{The Theory of Error-Correcting Codes}, North-Holland, 1977 (Reed--Muller codes and their duality).
\end{enumerate}

\end{document}